\documentclass[11pt]{article}
\usepackage[margin=2.4cm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}
\theoremstyle{remark}
\title{Twelve codimension-11 components of the cubic center variety}
\author{David Niedbala Giraudin\\ \small Independent researcher, France \quad ORCID 0009-0009-1526-1178}
\date{1 January 2027}
\begin{document}
\maketitle
\begin{abstract}
We construct twelve components of codimension $11$ of the degree-$3$ center variety, of Steiner types
$11_3$, $11_6$, $11_{12}$, $11_{23}$, $11_{35}$, $11_{36}$, $11_{54}$, $11_{62}$, $11_{72}$, $11_{75}$, $11_{83}$ and $11_{89}$. For six of them (families A--F) we give explicit
one-parameter families over $\mathbb{Q}$ with Darboux integrating factors and explicit real centers: the invariant curves are
the tricuspidal quartic with a conic and a line (A), two cuspidal cubics (B), a quartic with an $A_5$ point and an osculating
conic (C), the three-nodal quartic of von Bothmer with two of its three special lines (D, E), and a cuspidal and a nodal cubic
with a rational first integral (F). The other six come from two configurations with a rational first integral: two lines $X,Y$, two
quintics $A,B$ and an octic $G$ with $B^3Z-X^3Y^8A=\kappa G^2$ (types $11_{75}$, $11_{83}$, $11_{89}$), and two lines, a
quintic $A$, a sextic $B$ and a nonic $G$ with $B^3-X^7Y^4Z^2A=\kappa G^2$ (types $11_{12}$, $11_{35}$, $11_{23}$); in each
case the three choices of line at infinity $Z$, $Y$, $X$ give the three types. In every case the focal Jacobian has rank $11$ and the family sweeps a
$3$-dimensional set of normalized forms, so each is a component of codimension exactly $11$. To our knowledge none of these
types is among the codimension-11 types realized in the literature. Nothing in this note has been checked by a third party.
\end{abstract}

\section{Family A (type $11_6$)}
Put $m=\tfrac34(r^2-1)$ and
\begin{align*}
C_4&=X^2Y^2+Y^2Z^2+Z^2X^2-2XYZ(X+Y+Z),\\
C_2&=-(4m+3)X^2+2m(3m+2)X(Y+Z)+m^4(Y^2+Z^2)-2m(m^3+6m^2+6m+2)YZ .
\end{align*}
$C_4$ has three cusps. With the parametrization $(X:Y:Z)=(t^2(1+t)^2:(1+t)^2:t^2)$ of $C_4$, the conic $C_2$ meets $C_4$
with multiplicity $3$ at the two parameters $a$, $-1-a$ with $a(a+1)=m$, and transversally at $t=(\pm1-r)/(2r)$.
For $r=3$ this is the conic of von Bothmer \cite[\S7.2]{vB}.
Take as line at infinity
\[ L_\infty:\ (r-1)^2Y-(r+1)^2Z=0, \]
which passes through the cusp $(1:0:0)$ and through one transversal point of $C_4\cap C_2$,
and the affine chart $X=u$, $Z=(r-1)^2v$, $Y=(r+1)^2v+1$. Let
\[ L=4r^2u-(r^2-1)^2v+\frac{(r-1)^3(3r+1)^3}{16r}, \]
and let $\omega_r=P\,du+Q\,dv$ with $P,Q$ given in Appendix~A.

\begin{theorem}[PROVED; identities over $\mathbb{Q}(r)$ checked by computer algebra]\label{t1}
\begin{enumerate}
\item $C_4$, $C_2$, $L$ are invariant curves of $\omega_r$, with cofactors $K_4,K_2,K_L$ satisfying
$-\tfrac56K_4-\tfrac12K_2-\tfrac23K_L+(Q_u-P_v)=0$. Hence $C_4^{-5/6}C_2^{-1/2}L^{-2/3}$ is an integrating factor.
\item The point
\[ (u_0,v_0)=\Bigl(-\frac{(r-1)^2(3r-1)(3r+1)}{48r(r^2+1)},\ -\frac{(2r+1)(3r+1)}{12r(r+1)(r^2+1)}\Bigr) \]
is a zero of $\omega_r$ with symmetric linear part of determinant
\[ \Delta(r)=-\frac{(r-1)^8(3r-1)^2(3r+1)^2(3r^2-2)(3r^2-1)^2(3r^2+1)^2}{9r^2(r^2+1)^2}, \]
and $C_4C_2L$ does not vanish there when $\Delta(r)\neq0$.
\item Consequently, whenever $\Delta(r)\ne0$ (and $r\neq0,\pm1$), $(u_0,v_0)$ is a non-degenerate center over $\mathbb{C}$; for real $r$ it is a
\emph{real} center if and only if $3r^2<2$.
\end{enumerate}
\end{theorem}

\begin{theorem}[rank: VERIFIED by computation modulo $p$; dimension: exact over $\mathbb{Q}$]\label{t2}
\begin{enumerate}
\item For $(r,p)$ in
$\{(\tfrac12,29),(\tfrac12,41),(3,29),(3,37),$ $(3,41),(2,37),(\tfrac35,29)\}$,
after normalization of
the linear part to $x\,dx+y\,dy$ modulo $p$, the focal values $s_1,\dots,s_{13}$ vanish and their Jacobian with respect
to the $14$ coefficients has rank $11$.
\item At $r=\tfrac12$ and $r=3$, the tangent directions given by $\partial_r$, by scaling of $\omega$ and by
$\mathfrak{gl}_2$ acting on $(u,v)$ are linearly independent ($6$ vectors of rank $6$).
\item Modulo $29$, for $r=\tfrac12,3,\tfrac35$, the seven generators of Steiner's ideal $I_{11,6}$ \cite{St,CF} vanish
at the normalized point.
\end{enumerate}
\end{theorem}

By (2) the normalized forms obtained from the family fill a set of dimension $3$ consisting of centers; by (1) the
Zariski tangent space of the center variety at such a point has dimension at most $14-11=3$. Hence the family is dense
in an irreducible component of codimension exactly $11$ of the center variety of normalized degree-3 forms, smooth at
these points, and by Theorem~\ref{t1}(3) this component contains real centers.

\section{Family B (type $11_{54}$)}
Let $C=x^3-y^2z$ and $C'_k=k^2G_2+kG_1+G_0$ with the cubics $G_i$ of Appendix~B. For generic $k$, $C'_k$ is a cuspidal
cubic with cusp at $(a:ka:1)$, $a=(4k-1)/(k^2-4k+6)$, and $C\cdot C'_k$ has intersection multiplicity $6$ at $(1:1:1)$.
Take as line at infinity the line through $(1:1:1)$ and the cusp of $C'_k$,
\[ L_\infty:\ 3(k+2)(x-z)+(k-7)(y-z)=0, \]
with the chart $x=u$, $y=v$, $z=\bigl(3(k+2)u+(k-7)v-1\bigr)/(4k-1)$, and let $\omega_k=P\,du+Q\,dv$ with $P,Q$ of
Appendix~B.

\begin{theorem}[PROVED; identities over $\mathbb{Q}(k)$ checked by computer algebra]\label{t3}
\begin{enumerate}
\item $C$ and $C'_k$ are invariant curves of $\omega_k$ with cofactors satisfying $-\tfrac56K_C+\tfrac16K_{C'}+(Q_u-P_v)=0$;
hence $C^{-5/6}C'^{1/6}$ is an integrating factor.
\item The point $(u_0,v_0)=\Bigl(\dfrac{22k^2-53k+22}{486(k-1)^2},\ -\dfrac{(4k-1)(11k-8)}{486(k-1)^2}\Bigr)$ is a zero of
$\omega_k$ with symmetric linear part of determinant
\[ \Delta(k)=-\frac{(4k-1)(11k-2)^2(11k^2-46k+26)(44k^2-100k+83)}{1458(k-1)^2}, \]
and $CC'_k$ does not vanish there when $\Delta(k)\ne0$.
\item Whenever $\Delta(k)\neq0$, $k\ne1$, the point is a non-degenerate center over $\mathbb{C}$; for real $k$ it is a real center
if and only if $(4k-1)(11k^2-46k+26)<0$, e.g.\ for $k=2,3$.
\end{enumerate}
\end{theorem}

\begin{theorem}[rank: VERIFIED modulo $p$; dimension: exact over $\mathbb{Q}$]\label{t4}
For $(k,p)$ in
\[\{(3,29),(5,29),(7,29),(\tfrac52,29),(0,29),(7,37),(2,41),(\tfrac32,41)\}\]
the normalized form has
$s_1=\dots=s_{13}=0$ and focal Jacobian of rank $11$; for $p=29$ the nine generators of Steiner's ideal $I_{11,54}$
vanish. At $k=2$ and $k=3$ the six tangent directions ($\partial_k$, scaling, $\mathfrak{gl}_2$) have rank $6$.
\end{theorem}
As for family A, this gives a component of codimension exactly $11$, smooth at these points, containing real centers.

\section{Family C (type $11_{62}$)}
Let $C_2=yz-x^2$ and, for a parameter $\lambda$,
\[ C_4=C_2^2+y\Bigl(x+\frac y4\Bigr)C_2+y^3\Bigl(\frac z{12}-\frac{4\lambda-1}{16}\,y\Bigr). \]
At $(0:0:1)$, writing $w=y-x^2$, the local equation is $w^2+x^3w+\tfrac1{12}x^6+\dots$, so $C_4$ has an $A_5$ point there
(two smooth branches with contact of order $3$) and $C_2$ meets $C_4$ there with multiplicity $6$. The line
\[ L_\infty:\ 3x+3\lambda y+2z=0 \]
is a bitangent of $C_4$: on it $C_4$ restricts to $\bigl(x^2+xy+\tfrac{6\lambda-1}4y^2\bigr)^2$. Use the chart $x=u$, $y=v$,
$z=(1-3u-3\lambda v)/2$ and let $\omega_\lambda=P\,du+Q\,dv$ with $P,Q$ of Appendix~C.

\begin{theorem}[PROVED; identities over $\mathbb{Q}(\lambda)$ checked by computer algebra]\label{t5}
\begin{enumerate}
\item $C_4$ and $C_2$ are invariant with cofactors satisfying $\tfrac56K_4-3K_2+(Q_u-P_v)=0$; hence $C_4^{5/6}C_2^{-3}$ is an
integrating factor.
\item The point $(u_0,v_0)=\Bigl(-\dfrac{5(4\lambda-1)}{4(3\lambda-1)(8\lambda-3)},\ \dfrac{2(6\lambda-1)}{3(3\lambda-1)(8\lambda-3)}\Bigr)$ is a
zero of $\omega_\lambda$ with symmetric linear part of determinant
\[ \Delta(\lambda)=\frac{(4\lambda-1)(12\lambda-7)^2\,g(\lambda)}{36(3\lambda-1)^2(8\lambda-3)^3},\qquad g(\lambda)=6912\lambda^3-13824\lambda^2+6012\lambda-725, \]
and $C_4C_2$ does not vanish there when $\Delta(\lambda)(36\lambda-11)\ne0$.
\item Whenever these quantities do not vanish the point is a non-degenerate center over $\mathbb{C}$; for real $\lambda$ it is
a real center if and only if $(4\lambda-1)(8\lambda-3)g(\lambda)>0$, e.g.\ for $\lambda=2$.
\end{enumerate}
\end{theorem}

\begin{theorem}[rank: VERIFIED modulo $p$; dimension: exact over $\mathbb{Q}$]\label{t6}
For $(\lambda,p)$ in
\[\{(\tfrac23,29),(-1,29),(\tfrac54,29),(2,37),(-1,37),(4,37),(\tfrac23,41),(-1,41)\}\]
the normalized form has $s_1=\dots=s_{13}=0$ and focal Jacobian of rank $11$; for $p=29$ the fifteen generators of
Steiner's ideal $I_{11,62}$ vanish. At $\lambda=2$ and $\lambda=\tfrac12$ the six tangent directions have rank $6$.
\end{theorem}
As before, this gives a component of codimension exactly $11$, smooth at these points, containing real centers.

\section{Family D (type $11_{72}$)}
Let $C_4$ be the quartic parametrized by $(s:t)\mapsto(s^4:st^3:(s-t)^2(s+\lambda t)^2)$, i.e.
\begin{multline*}
C_4=\lambda^6(x^2y^2-2xy^3+y^4)-9\lambda^4xy^2z+\lambda^3(2x^3y-4x^2y^2+6x^2yz+2xy^3+12xy^2z)\\
-\lambda^2(18x^2yz+9xy^2z+6xyz^2)+\lambda(18x^2yz+6xyz^2)+x^4-2x^3y-3x^3z+x^2y^2-6x^2yz+3x^2z^2-xz^3 .
\end{multline*}
This is the quartic of von Bothmer's construction of type $11_{53}$ \cite[\S7.4]{vB}: it has three nodes, $x=0$ is a
hyperflex line (contact $4$ at $B=(0:0:1)$), $y=0$ is a flex line (contact $3$ at $(1:0:1)$, passing through $B$) and
$z=0$ is a bitangent. There the line at infinity is the bitangent; here we keep $x=0$ and $z=0$ as invariant curves and
take the flex line $y=0$ as line at infinity, with the chart $u=x$, $v=z$ (on $y=1$). Let $\omega_\lambda=P\,du+Q\,dv$ with
$P,Q$ of Appendix~D.

\begin{theorem}[PROVED; identities over $\mathbb{Q}(\lambda)$ checked by computer algebra]\label{t7}
\begin{enumerate}
\item $C_4$, $u$ and $v$ are invariant with cofactors satisfying $-K_4-\tfrac16K_u-\tfrac12K_v+(Q_u-P_v)=0$; hence
$C_4^{-1}u^{-1/6}v^{-1/2}$ is an integrating factor.
\item The point $(u_0,v_0)=\Bigl(\dfrac{\lambda(\lambda^2-6\lambda+1)}{4(\lambda-1)},\ -\dfrac{(\lambda+1)^2(\lambda^2-\lambda+1)}{4(\lambda-1)}\Bigr)$
is a zero of $\omega_\lambda$ with symmetric linear part of determinant
\[ \Delta(\lambda)=-\frac{3\lambda^2(\lambda+1)^2(\lambda^2-10\lambda+1)(\lambda^2-6\lambda+1)(\lambda^2-4\lambda+1)^2(\lambda^2-\lambda+1)^2}{32(\lambda-1)^2}, \]
and $C_4uv$ does not vanish there when $\Delta(\lambda)\ne0$.
\item Whenever $\Delta(\lambda)\neq0$ the point is a non-degenerate center over $\mathbb{C}$; for real $\lambda$ it is a real
center if and only if $(\lambda^2-10\lambda+1)(\lambda^2-6\lambda+1)<0$, e.g.\ for $\lambda=6,7,8,9$.
\end{enumerate}
\end{theorem}

\begin{theorem}[rank: VERIFIED modulo $p$; dimension: exact over $\mathbb{Q}$]\label{t8}
For $(\lambda,p)$ in
\[\{(4,29),(5,29),(11,29),(6,37),(\tfrac23,37),(-2,37),(5,41),(\tfrac23,41)\}\]
the normalized form has $s_1=\dots=s_{13}=0$ and focal Jacobian of rank $11$; for $p=29$ the generators of Steiner's
ideal $I_{11,72}$ vanish. At $\lambda=4$ and $\lambda=5$ the six tangent directions have rank $6$.
\end{theorem}
As before, this gives a component of codimension exactly $11$, smooth at these points, containing real centers.

\section{Family E (type $11_{36}$)}
Keep the quartic $C_4$ of family D and its three lines. Now take $y=0$ (flex line) and $z=0$ (bitangent) as invariant
curves and the hyperflex line $x=0$ as line at infinity, with the chart $u=y$, $v=z$ (on $x=1$). Let
$\omega_\lambda=P\,du+Q\,dv$ with $P,Q$ of Appendix~E.

\begin{theorem}[PROVED; identities over $\mathbb{Q}(\lambda)$ checked by computer algebra]\label{t9}
\begin{enumerate}
\item $C_4$, $u$, $v$ are invariant with cofactors satisfying $-K_4-\tfrac13K_u-\tfrac12K_v+(Q_u-P_v)=0$; hence
$C_4^{-1}u^{-1/3}v^{-1/2}$ is an integrating factor.
\item The point $(u_0,v_0)=\Bigl(\dfrac{4(\lambda-1)}{\lambda(\lambda^2-6\lambda+1)},\ -\dfrac{(\lambda+1)^2(\lambda^2-\lambda+1)}{\lambda(\lambda^2-6\lambda+1)}\Bigr)$
is a zero of $\omega_\lambda$ with symmetric linear part of determinant
\[ \Delta(\lambda)=-\frac{24(\lambda-1)^2(\lambda+1)^2(\lambda^2-10\lambda+1)(\lambda^2-4\lambda+1)^2(\lambda^2-\lambda+1)^2}{\lambda^2(\lambda^2-6\lambda+1)^3}, \]
and $C_4uv$ does not vanish there when $\Delta(\lambda)\ne0$.
\item Whenever $\Delta(\lambda)\neq0$ the point is a non-degenerate center over $\mathbb{C}$; for real $\lambda$ it is a real
center if and only if $(\lambda^2-10\lambda+1)(\lambda^2-6\lambda+1)<0$, e.g.\ for $\lambda=6,7,8,9$.
\end{enumerate}
\end{theorem}

\begin{theorem}[rank: VERIFIED modulo $p$; dimension: exact over $\mathbb{Q}$]\label{t10}
For the same pairs $(\lambda,p)$ as in Theorem~\ref{t8} the normalized form has $s_1=\dots=s_{13}=0$ and focal Jacobian
of rank $11$; for $p=29$ the generators of Steiner's ideal $I_{11,36}$ vanish. At $\lambda=4$ and $\lambda=5$ the six
tangent directions have rank $6$.
\end{theorem}
Hence a component of codimension exactly $11$ containing real centers. With von Bothmer's choice (bitangent at infinity,
type $11_{53}$), the three choices of line at infinity among the three special lines of this quartic give three distinct
components $11_{53}$, $11_{72}$, $11_{36}$.

\section{Family F (type $11_3$): a rational first integral}
Let $K=y^2z-x^3$ and let $C_2=yz-6x^2+12xy-8y^2$. On $C_2$, parametrized by $(x:y:z)=(w:w^2:6-12w+8w^2)$, one has
$K|_{C_2}=w^3(2w-1)^3$: the conic has contact of order $3$ with $K$ at the cusp and at one further point. For a parameter
$L$ put
\[ \ell=-\Bigl(\frac L2+4\Bigr)x+Ly+z . \]
There is a unique cubic $N=N_L$ (Appendix F) with
\[ N\big|_{C_2}=w(2w-1)\,\ell\big|_{C_2}^{\,2}\qquad\text{and}\qquad C_2^2\ \big|\ N^3-K\ell^6 , \]
so that $N^3-K\ell^6=C_2^2\,C_5$ for a quintic $C_5$. In the chart $x=u$, $y=v$, $z=1+(\tfrac L2+4)u-Lv$ (so that
$\ell$ is the line at infinity) the function $H=N^3/K$ is a first integral of
\[ \omega_L=\frac{3K\,dN-N\,dK}{C_2}=P\,du+Q\,dv , \]
a polynomial $1$-form of degree $3$ (Appendix F).

\begin{theorem}[PROVED; identities over $\mathbb{Q}(L)$ checked by computer algebra]\label{t11}
\begin{enumerate}
\item The division by $C_2$ is exact; $K$, $N$ and $C_2$ are invariant, and $K^{-1}N^{-1}C_2$ is an integrating factor.
\item The point $(u_0,v_0)=\Bigl(-\dfrac{2(L^2-17L+88)}{(L-16)^2(L+2)},\ -\dfrac{18(L-12)}{(L-16)^2(L+2)}\Bigr)$ is a zero of
$\omega_L$ with symmetric linear part of determinant
\[ \Delta(L)=-\frac{288\,(4L^2-89L+688)\,(2L^3-42L^2+375L-1712)}{(L-16)^2(L+2)^3}, \]
and $KNC_2$ does not vanish there when $\Delta(L)(L-40)\neq0$.
\item Whenever these do not vanish the point is a non-degenerate center over $\mathbb{C}$; for real $L$ it is a real center if
and only if $(2L^3-42L^2+375L-1712)(L+2)<0$, i.e.\ for $-2<L<L_1\approx11.039$ (the real root of the cubic).
\end{enumerate}
\end{theorem}

\begin{theorem}[rank: VERIFIED modulo $p$; dimension: exact over $\mathbb{Q}$]\label{t12}
For $(L,p)$ in
\[\{(3,29),(-5,29),(2,29),(11,29),(3,37),(1,37),(9,37),(-5,41),(2,41)\}\]
the normalized form has
$s_1=\dots=s_{13}=0$ and focal Jacobian of rank $11$; for $p=29$ the generators of Steiner's ideal $I_{11,3}$ vanish.
At $L=3$ and $L=-5$ the six tangent directions have rank $6$.
\end{theorem}
Hence a component of codimension exactly $11$ containing real centers, whose general member has a rational first
integral of degree $9$.

\section{Family G (types $11_{75}$, $11_{83}$, $11_{89}$)}
Let $A,B$ be the quintics and $G$ the octic of Appendix~G and $\kappa=-128/9$. Then
\[ B^3Z-X^3Y^8A=\kappa\,G^2 \]
identically. Hence the rational function $H=B^3Z/(X^3Y^8A)$ satisfies $H-1=\kappa G^2/(X^3Y^8A)$: its fibre $H=1$ is the double curve
$G^2$, so $dH$ vanishes along $G$.
In each of the three charts $Z=1$, $Y=1$, $X=1$ (coordinates $(u,v)=(X,Y)$, $(X,Z)$, $(Y,Z)$ respectively), put
\[ \omega=\frac{BA\,uv\;d\log H}{G}=P\,du+Q\,dv . \]

\begin{theorem}[PROVED by exact computation over $\mathbb{Q}$]\label{t13}
In each chart the division by $G$ is exact and $\omega$ has degree $3$; $A$, $B$, $G$, $u$, $v$ are invariant and
$G/(ABuv)$ is an integrating factor. The point
\[ (u_0,v_0)=\bigl(-\tfrac{43}{65},\tfrac{49536}{5915}\bigr),\quad \bigl(-\tfrac{91}{1152},\tfrac{5915}{49536}\bigr),\quad
\bigl(-\tfrac{1152}{91},-\tfrac{65}{43}\bigr) \]
(for the charts $Z=1$, $Y=1$, $X=1$) is a zero of $\omega$ off the invariant curves, with symmetric non-degenerate linear part;
it is a center over $\mathbb{C}$ (over $\mathbb{R}$ an integrable saddle).
\end{theorem}

\begin{theorem}[VERIFIED by computation]\label{t14}
\begin{enumerate}
\item Modulo $29$, $37$ and $53$ the normalized form has $s_1=\dots=s_{13}=0$ and focal Jacobian of rank $11$, in all three charts;
modulo $29$ the generators of Steiner's ideals $I_{11,75}$, $I_{11,83}$, $I_{11,89}$ vanish respectively.
\item The solutions $(A,B,G,\kappa)$ of the identity form, near the given one, a smooth family of dimension $5$ (Jacobian of
full rank after fixing five coordinates, checked modulo $29$); modulo the four-dimensional group of rescalings it has one
parameter. The tangent vector $(dA,dB,dG,d\kappa)$ given in the ancillary file satisfies the linearized identity, and in each
chart the six directions (family, scaling, $\mathfrak{gl}_2$) have rank $6$ over $\mathbb{Q}$.
\end{enumerate}
\end{theorem}
Consequently each of the three charts gives a component of codimension exactly $11$. Real centers in these components are not
established: all members of the family that we computed give integrable saddles over $\mathbb{R}$.

\section{Family H (types $11_{12}$, $11_{35}$, $11_{23}$)}
Let $A$ be the quintic, $B$ the sextic and $G$ the nonic of Appendix~H, and $\kappa=-729/64$. Then
\[ B^3-X^7Y^4Z^2A=\kappa\,G^2 \]
identically, so that $H=B^3/(X^7Y^4Z^2A)$ satisfies $H-1=\kappa G^2/(X^7Y^4Z^2A)$. In each of the charts $Z=1$, $Y=1$, $X=1$
(coordinates as in family G) put $\omega=BA\,uv\,d\log H/G=P\,du+Q\,dv$.

\begin{theorem}[PROVED by exact computation over $\mathbb{Q}$]\label{t15}
In each chart the division by $G$ is exact and $\omega$ has degree $3$; $A$, $B$, $G$, $u$, $v$ are invariant and
$G/(ABuv)$ is an integrating factor. The point
\[ (u_0,v_0)=\bigl(\tfrac{48}{13},\tfrac{204}{91}\bigr),\quad \bigl(\tfrac{28}{17},\tfrac{91}{204}\bigr),\quad
\bigl(\tfrac{17}{28},\tfrac{13}{48}\bigr) \]
(for the charts $Z=1$, $Y=1$, $X=1$) is a zero of $\omega$ off the invariant curves, with symmetric non-degenerate linear part;
it is a center over $\mathbb{C}$ (over $\mathbb{R}$ an integrable saddle).
\end{theorem}

\begin{theorem}[VERIFIED by computation]\label{t16}
Modulo $29$ and $41$ the normalized form has $s_1=\dots=s_{13}=0$ and focal Jacobian of rank $11$ in all three charts; modulo
$29$ the generators of Steiner's ideals $I_{11,12}$, $I_{11,35}$, $I_{11,23}$ vanish respectively. The solutions of the
identity form near the given one a smooth family of dimension $5$ (one parameter modulo rescalings); the tangent vector given
in the ancillary file satisfies the linearized identity, and in each chart the six directions (family, scaling,
$\mathfrak{gl}_2$) have rank $6$ over $\mathbb{Q}$.
\end{theorem}
Consequently each chart gives a component of codimension exactly $11$. As for family G, real centers in these three
components are not established.

\section{Comparison with known components}
We computed modulo $29$ the Steiner type of the codimension-11 families of the literature:
Bondar--Sadovski\u{\i} \cite[Prop.~3.2]{To}: $11_{50}$; Torregrosa \cite[Thm.~1.1]{To}: $11_{64}$;
Torregrosa \cite[Thm.~1.2]{To}: $11_{58}$; \.Zo\l\c{a}dek's $CD_{31}$ \cite[Prop.~3.3]{To}: $11_{24}$.
The components of \cite{vB} are of types $11_2,11_{18},11_{25},11_{27},11_{53},11_{59}$ (Table~4 there);
the curves $C_4,C_2$ above are those of the construction of type $11_{25}$, with another line at infinity.
Types $11_3$, $11_6$, $11_{36}$, $11_{54}$, $11_{62}$, $11_{72}$, $11_{75}$, $11_{83}$, $11_{89}$, $11_{12}$, $11_{23}$ and $11_{35}$ are in none of these lists (fact established; novelty not verified beyond these sources).

\section*{Ancillary file and credits}
\texttt{VERIF\_CENTRES.py} (pure Python, a few seconds) replays Theorems~\ref{t1}, \ref{t3}, \ref{t5}, \ref{t7}, \ref{t9} and~\ref{t11} exactly at $40$ rational values of the parameter
and all of Theorems~\ref{t2}, \ref{t4}, \ref{t6}, \ref{t8}, \ref{t10} and~\ref{t12}, as well as Theorems~\ref{t13}, \ref{t15} and the computations of Theorems~\ref{t14}, \ref{t16} other than the rank of the Jacobian of the identity. The curves of families A, D and E and the blueprint are due to H.-C.~von Bothmer; the classification
uses the data of J.~Steiner. The computations were carried out by Claude (Anthropic) under the direction of the author.
Nothing has been checked by a third party.

\appendix
\section*{Appendix A: the form of family A}
{\small
\begin{align*}
P={}&\bigl(256 r^{3}\bigr)\,u^{2}v \\
 +&\bigl(64 r^{2}\bigr)\,u^{2} \\
 +&\bigl(- 128 r \left(r - 1\right) \left(r + 1\right) \left(3 r^{2} + 1\right) \left(4 r^{2} + 1\right)\bigr)\,uv^{2} \\
 +&\bigl(- 8 \left(r - 1\right) \left(87 r^{5} + 105 r^{4} + 82 r^{3} + 30 r^{2} + 15 r + 1\right)\bigr)\,uv \\
 +&\bigl(- 4 \left(r - 1\right) \left(r + 1\right) \left(3 r + 1\right) \left(6 r^{2} + 3 r + 1\right)\bigr)\,u \\
 +&\bigl(16 r \left(r - 1\right)^{3} \left(r + 1\right)^{3} \left(3 r - 1\right) \left(3 r + 1\right) \left(3 r^{2} + 2\right)\bigr)\,v^{3} \\
 +&\bigl(2 \left(r - 1\right)^{3} \left(r + 1\right) \left(3 r - 1\right) \left(3 r + 1\right) \left(3 r^{4} + 36 r^{3} + 16 r^{2} + 24 r + 1\right)\bigr)\,v^{2} \\
 +&\bigl(2 \left(r - 1\right)^{3} \left(r + 1\right) \left(3 r - 1\right) \left(3 r + 1\right) \left(3 r^{2} + 6 r + 1\right)\bigr)\,v,\\[4pt]
Q={}&\bigl(512 r^{3}\bigr)\,u^{3} \\
 +&\bigl(- 64 r \left(r - 1\right) \left(r + 1\right) \left(2 r^{2} - 1\right) \left(3 r^{2} + 5\right)\bigr)\,u^{2}v \\
 +&\bigl(8 \left(r - 1\right) \left(3 r + 1\right) \left(r^{2} - 2 r - 1\right) \left(9 r^{2} - 2 r - 3\right)\bigr)\,u^{2} \\
 +&\bigl(64 r \left(r - 1\right)^{3} \left(r + 1\right)^{3} \left(9 r^{2} + 5\right)\bigr)\,uv^{2} \\
 +&\bigl(- 2 \left(r - 1\right)^{3} \left(r + 1\right) \left(81 r^{6} - 87 r^{4} - 288 r^{3} - 301 r^{2} - 160 r - 13\right)\bigr)\,uv \\
 +&\bigl(- \left(r - 1\right)^{3} \left(r + 1\right) \left(3 r + 1\right) \left(27 r^{3} - 15 r^{2} - 39 r - 13\right)\bigr)\,u \\
 +&\bigl(- 12 r \left(r - 1\right)^{5} \left(r + 1\right)^{5} \left(9 r^{2} + 7\right)\bigr)\,v^{3} \\
 +&\bigl(\left(r - 1\right)^{5} \left(r + 1\right)^{3} \left(27 r^{4} - 162 r^{3} - 84 r^{2} - 126 r - 7\right)\bigr)\,v^{2} \\
 +&\bigl(\left(r - 1\right)^{5} \left(r + 1\right) \left(3 r + 1\right) \left(9 r^{3} - 21 r^{2} - 21 r - 7\right)\bigr)\,v.
\end{align*}

}
\section*{Appendix B: family B}
{\small
\begin{align*}
G_2&=513 x^{3} - 648 x^{2} y + 1296 x^{2} z + 288 x y^{2} - 1224 x y z + 288 x z^{2} - 56 y^{3} + 447 y^{2} z - 888 y z^{2} - 16 z^{3},\\
G_1&=- 2808 x^{3} + 2754 x^{2} y - 1620 x^{2} z - 1116 x y^{2} + 3042 x y z - 144 x z^{2} + 190 y^{3} - 912 y^{2} z + 606 y z^{2} + 8 z^{3},\\
G_0&=1080 x^{3} - 648 x^{2} y + 324 x^{2} z + 261 x y^{2} - 684 x y z + 18 x z^{2} - 44 y^{3} - 210 y^{2} z - 96 y z^{2} - z^{3}.
\end{align*}

\begin{align*}
P={}&\bigl(972 k \left(k - 1\right) \left(4 k - 1\right)\bigr)\,u^{3} \\
 +&\bigl(81 \left(k - 4\right) \left(k - 1\right) \left(4 k - 1\right)\bigr)\,u^{2}v \\
 +&\bigl(- 3 \left(4 k - 1\right) \left(23 k - 8\right)\bigr)\,u^{2} \\
 +&\bigl(- 81 \left(k - 1\right) \left(26 k^{2} + 65 k - 1\right)\bigr)\,uv^{2} \\
 +&\bigl(- 3 \left(4 k - 1\right) \left(11 k - 5\right)\bigr)\,uv \\
 +&\bigl(- 81 \left(k - 1\right) \left(8 k^{2} - 58 k - 13\right)\bigr)\,v^{3} \\
 +&\bigl(3 \left(226 k^{2} - 131 k - 32\right)\bigr)\,v^{2} \\
 +&\bigl(3 \left(4 k - 1\right)\bigr)\,v,\\[4pt]
Q={}&\bigl(- 81 \left(k - 1\right) \left(k + 8\right) \left(4 k - 1\right)\bigr)\,u^{3} \\
 +&\bigl(- 81 \left(k - 1\right) \left(2 k + 1\right) \left(5 k + 1\right)\bigr)\,u^{2}v \\
 +&\bigl(6 \left(4 k - 1\right)^{2}\bigr)\,u^{2} \\
 +&\bigl(- 81 \left(k - 1\right) \left(4 k^{2} - 62 k - 59\right)\bigr)\,uv^{2} \\
 +&\bigl(3 \left(128 k^{2} - 37 k - 19\right)\bigr)\,uv \\
 +&\bigl(- 2 \left(4 k - 1\right)\bigr)\,u \\
 +&\bigl(972 \left(k - 7\right) \left(k - 1\right)\bigr)\,v^{3} \\
 +&\bigl(6 \left(10 k^{2} - 221 k + 166\right)\bigr)\,v^{2} \\
 +&\bigl(- 2 \left(23 k - 8\right)\bigr)\,v.
\end{align*}

}
\section*{Appendix C: the form of family C}
{\small
\begin{align*}
P={}&\bigl(- 32 \left(3 \lambda  - 1\right)\bigr)\,u^{3} \\
 +&\bigl(- 88 \left(3 \lambda  - 1\right)\bigr)\,u^{2}v \\
 +&\bigl(-8\bigr)\,u^{2} \\
 +&\bigl(- 48 \left(\lambda  + 1\right) \left(3 \lambda  - 1\right)\bigr)\,uv^{2} \\
 +&\bigl(48 \left(\lambda  - 1\right)\bigr)\,uv \\
 +&\bigl(6 \left(2 \lambda  - 3\right) \left(3 \lambda  - 1\right)\bigr)\,v^{3} \\
 +&\bigl(- 2 \left(24 \lambda  + 1\right)\bigr)\,v^{2} \\
 +&\bigl(12\bigr)\,v,\\[4pt]
Q={}&\bigl(8 \left(3 \lambda  - 1\right)\bigr)\,u^{3} \\
 +&\bigl(- 8 \left(3 \lambda  - 1\right) \left(6 \lambda  - 1\right)\bigr)\,u^{2}v \\
 +&\bigl(6 \left(4 \lambda  + 1\right)\bigr)\,u^{2} \\
 +&\bigl(- 6 \left(3 \lambda  - 1\right) \left(22 \lambda  - 5\right)\bigr)\,uv^{2} \\
 +&\bigl(84 \lambda  - 23\bigr)\,uv \\
 +&\bigl(-4\bigr)\,u \\
 +&\bigl(- 12 \lambda  \left(3 \lambda  - 1\right) \left(6 \lambda  - 1\right)\bigr)\,v^{3} \\
 +&\bigl(108 \lambda ^{2} - 75 \lambda  + 10\bigr)\,v^{2} \\
 +&\bigl(5 - 12 \lambda \bigr)\,v.
\end{align*}

}
\section*{Appendix D: the form of family D}
{\small
\begin{align*}
P={}&\bigl(- 7 \left(\lambda ^{2} - \lambda  + 1\right)\bigr)\,u^{2}v \\
 +&\bigl(- 5 \lambda ^{2} + 18 \lambda  - 5\bigr)\,uv^{2} \\
 +&\bigl(- \left(\lambda  - 1\right) \left(\lambda ^{2} - \lambda  + 1\right) \left(\lambda ^{2} + \lambda  + 1\right)\bigr)\,uv \\
 +&\bigl(- \lambda \bigr)\,v^{3} \\
 +&\bigl(- 5 \lambda ^{2} \left(\lambda  - 1\right)\bigr)\,v^{2} \\
 +&\bigl(- 5 \lambda ^{3} \left(\lambda ^{2} - \lambda  + 1\right)\bigr)\,v,\\[4pt]
Q={}&\bigl(3 \left(\lambda ^{2} - \lambda  + 1\right)\bigr)\,u^{3} \\
 +&\bigl(9 \left(\lambda  - 1\right)^{2}\bigr)\,u^{2}v \\
 +&\bigl(3 \left(\lambda  - 1\right) \left(\lambda ^{2} - \lambda  + 1\right) \left(\lambda ^{2} + \lambda  + 1\right)\bigr)\,u^{2} \\
 +&\bigl(- 3 \lambda \bigr)\,uv^{2} \\
 +&\bigl(- 9 \lambda ^{2} \left(\lambda  - 1\right)\bigr)\,uv \\
 +&\bigl(- 3 \lambda ^{3} \left(\lambda ^{2} - \lambda  + 1\right)\bigr)\,u.
\end{align*}

}
\section*{Appendix E: the form of family E}
{\small
\begin{align*}
P={}&\bigl(- 8 \lambda ^{3} \left(\lambda ^{2} - \lambda  + 1\right)\bigr)\,u^{2}v \\
 +&\bigl(- 14 \lambda ^{2} \left(\lambda  - 1\right)\bigr)\,uv^{2} \\
 +&\bigl(2 \left(\lambda  - 1\right) \left(\lambda ^{2} - \lambda  + 1\right) \left(\lambda ^{2} + \lambda  + 1\right)\bigr)\,uv \\
 +&\bigl(- 4 \lambda \bigr)\,v^{3} \\
 +&\bigl(4 \left(\lambda ^{2} + 1\right)\bigr)\,v^{2} \\
 +&\bigl(- 4 \left(\lambda ^{2} - \lambda  + 1\right)\bigr)\,v,\\[4pt]
Q={}&\bigl(3 \lambda ^{3} \left(\lambda ^{2} - \lambda  + 1\right)\bigr)\,u^{3} \\
 +&\bigl(9 \lambda ^{2} \left(\lambda  - 1\right)\bigr)\,u^{2}v \\
 +&\bigl(- 3 \left(\lambda  - 1\right) \left(\lambda ^{2} - \lambda  + 1\right) \left(\lambda ^{2} + \lambda  + 1\right)\bigr)\,u^{2} \\
 +&\bigl(3 \lambda \bigr)\,uv^{2} \\
 +&\bigl(- 9 \left(\lambda  - 1\right)^{2}\bigr)\,uv \\
 +&\bigl(- 3 \left(\lambda ^{2} - \lambda  + 1\right)\bigr)\,u.
\end{align*}

}
\section*{Appendix F: family F}
{\small
\begin{align*}
N={}&\bigl(6 \left(L - 16\right)\bigr)\,u^{3} \\
 +&\bigl(- \left(L - 16\right) \left(L + 20\right)\bigr)\,u^{2}v \\
 +&\bigl(-12\bigr)\,u^{2} \\
 +&\bigl(\frac{\left(L - 16\right) \left(L + 8\right) \left(L + 56\right)}{24}\bigr)\,uv^{2} \\
 +&\bigl(48\bigr)\,uv \\
 +&\bigl(-1\bigr)\,u \\
 +&\bigl(- \frac{\left(L - 16\right) \left(L + 8\right)^{2}}{12}\bigr)\,v^{3} \\
 +&\bigl(\frac{\left(L - 40\right) \left(L + 8\right)}{12}\bigr)\,v^{2} \\
 +&\bigl(4\bigr)\,v.
\end{align*}

\begin{align*}
P={}&\bigl(72 \left(L - 16\right)\bigr)\,u^{3} \\
 +&\bigl(72 \left(L - 16\right)\bigr)\,u^{2}v \\
 +&\bigl(-72\bigr)\,u^{2} \\
 +&\bigl(- 18 \left(L - 16\right) \left(3 L + 16\right)\bigr)\,uv^{2} \\
 +&\bigl(6 \left(L - 64\right)\bigr)\,uv \\
 +&\bigl(\left(L - 16\right) \left(L^{2} + 76 L - 32\right)\bigr)\,v^{3} \\
 +&\bigl(- 24 \left(L - 52\right)\bigr)\,v^{2} \\
 +&\bigl(-36\bigr)\,v,\\[4pt]
Q={}&\bigl(- 6 \left(L - 16\right) \left(L + 20\right)\bigr)\,u^{3} \\
 +&\bigl(18 L \left(L - 16\right)\bigr)\,u^{2}v \\
 +&\bigl(288\bigr)\,u^{2} \\
 +&\bigl(2 \left(L - 16\right) \left(L + 8\right) \left(L + 14\right)\bigr)\,uv^{2} \\
 +&\bigl(- 12 \left(L - 16\right)\bigr)\,uv \\
 +&\bigl(24\bigr)\,u \\
 +&\bigl(- 6 L \left(L - 16\right) \left(L + 8\right)\bigr)\,v^{3} \\
 +&\bigl(4 \left(L - 28\right) \left(L + 8\right)\bigr)\,v^{2} \\
 +&\bigl(48\bigr)\,v.
\end{align*}

}
\section*{Appendix G: the configuration of family G}
{\small
\begin{align*}
A&=\frac{1}{6262062317568}\bigl(+9437184X^{3}Y^{2}-58720256X^{3}YZ+150994944X^{3}Z^{2}\\
&\quad +4153344X^{2}Y^{3}-72450048X^{2}Y^{2}Z+360185856X^{2}YZ^{2}\\
&\quad -707788800X^{2}Z^{3}+456976XY^{4}-16154112XY^{3}Z+159553536XY^{2}Z^{2}\\
&\quad -639762432XYZ^{3}+962592768XZ^{4}-753571Y^{4}Z+14582400Y^{3}Z^{2}\\
&\quad -105498624Y^{2}Z^{3}+338296832YZ^{4}-405798912Z^{5}\bigr),\\
B&=\frac{1}{1179648}\bigl(+65536X^{2}Y^{3}-983040X^{2}Y^{2}Z+4718592X^{2}YZ^{2}\\
&\quad -9437184X^{2}Z^{3}+11648XY^{4}-365056XY^{3}Z+3360768XY^{2}Z^{2}\\
&\quad -12976128XYZ^{3}+18874368XZ^{4}-21609Y^{4}Z+395136Y^{3}Z^{2}\\
&\quad -2709504Y^{2}Z^{3}+8257536YZ^{4}-9437184Z^{5}\bigr),\\
G&=\frac{1}{4831838208}\bigl(+1572864X^{3}Y^{5}-94371840X^{3}Y^{4}Z+1207959552X^{3}Y^{3}Z^{2}\\
&\quad -7247757312X^{3}Y^{2}Z^{3}+21743271936X^{3}YZ^{4}\\
&\quad -28991029248X^{3}Z^{5}+346112X^{2}Y^{6}-32980992X^{2}Y^{5}Z\\
&\quad +711917568X^{2}Y^{4}Z^{2}-6648496128X^{2}Y^{3}Z^{3}\\
&\quad +32246857728X^{2}Y^{2}Z^{4}-81537269760X^{2}YZ^{5}\\
&\quad +86973087744X^{2}Z^{6}-2568384XY^{6}Z+103977216XY^{5}Z^{2}\\
&\quad -1530676224XY^{4}Z^{3}+11318722560XY^{3}Z^{4}-45808091136XY^{2}Z^{5}\\
&\quad +97844723712XYZ^{6}-86973087744XZ^{7}+3176523Y^{6}Z^{2}\\
&\quad -87127488Y^{5}Z^{3}+995742720Y^{4}Z^{4}-6069288960Y^{3}Z^{5}\\
&\quad +20808990720Y^{2}Z^{6}-38050725888YZ^{7}+28991029248Z^{8}\bigr).
\end{align*}

}
\section*{Appendix H: the configuration of family H}
{\small
\begin{align*}
A&=\frac{887503681}{24100653779712}\bigl(+25858588X^{4}Y-11839520X^{3}Y^{2}-124614792X^{3}YZ-3814209X^{3}Z^{2}\\
&\quad +2216256X^{2}Y^{3}+21630816X^{2}Y^{2}Z+160772040X^{2}YZ^{2}\\
&\quad +26474364X^{2}Z^{3}-197120XY^{4}-273024XY^{3}Z+11444976XY^{2}Z^{2}\\
&\quad -14568336XYZ^{3}-60492420XZ^{4}+7168Y^{5}-18432Y^{4}Z\\
&\quad -1119744Y^{3}Z^{2}+10824192Y^{2}Z^{3}-37371456YZ^{4}+45349632Z^{5}\bigr),\\
B&=\frac{1}{236196}\bigl(-923521X^{4}Y^{2}+422840X^{3}Y^{3}+830304X^{3}Y^{2}Z\\
&\quad +2179548X^{3}YZ^{2}-79152X^{2}Y^{4}+380160X^{2}Y^{3}Z\\
&\quad +1371168X^{2}Y^{2}Z^{2}-6584328X^{2}YZ^{3}-321489X^{2}Z^{4}+7040XY^{5}\\
&\quad -122688XY^{4}Z+782784XY^{3}Z^{2}-2076192XY^{2}Z^{3}+1417176XYZ^{4}\\
&\quad +1653372XZ^{5}-256Y^{6}+6912Y^{5}Z-77760Y^{4}Z^{2}+466560Y^{3}Z^{3}\\
&\quad -1574640Y^{2}Z^{4}+2834352YZ^{5}-2125764Z^{6}\bigr),\\
G&=\frac{1}{774840978}\bigl(+1775007362X^{6}Y^{3}-1219047720X^{5}Y^{4}-2393766432X^{5}Y^{3}Z\\
&\quad +7854546105X^{5}Y^{2}Z^{2}+367732416X^{4}Y^{5}-548000640X^{4}Y^{4}Z\\
&\quad +1260090108X^{4}Y^{3}Z^{2}-27259139790X^{4}Y^{2}Z^{3}\\
&\quad -3707411148X^{4}YZ^{4}-61888640X^{3}Y^{6}+564760512X^{3}Y^{5}Z\\
&\quad -334990080X^{3}Y^{4}Z^{2}-7704013680X^{3}Y^{3}Z^{3}\\
&\quad +10740619440X^{3}Y^{2}Z^{4}+20733284880X^{3}YZ^{5}+364568526X^{3}Z^{6}\\
&\quad +6122496X^{2}Y^{7}-119149056X^{2}Y^{6}Z+822669696X^{2}Y^{5}Z^{2}\\
&\quad -1845478080X^{2}Y^{4}Z^{3}-4094064000X^{2}Y^{3}Z^{4}\\
&\quad +25463818368X^{2}Y^{2}Z^{5}-31210467048X^{2}YZ^{6}\\
&\quad -2812385772X^{2}Z^{7}-337920XY^{8}+10450944XY^{7}Z\\
&\quad -137604096XY^{6}Z^{2}+995452416XY^{5}Z^{3}-4232632320XY^{4}Z^{4}\\
&\quad +10317041280XY^{3}Z^{5}-12142363968XY^{2}Z^{6}+1377495072XYZ^{7}\\
&\quad +7231849128XZ^{8}+8192Y^{9}-331776Y^{8}Z+5971968Y^{7}Z^{2}\\
&\quad -62705664Y^{6}Z^{3}+423263232Y^{5}Z^{4}-1904684544Y^{4}Z^{5}\\
&\quad +5714053632Y^{3}Z^{6}-11019960576Y^{2}Z^{7}+12397455648YZ^{8}\\
&\quad -6198727824Z^{9}\bigr).
\end{align*}

}
\end{document}